\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{The sharp cost and spectrum of nearly critical wells}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath,amssymb}

\usepackage{tikz}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  How much attractive potential is needed to put many modes near
the binding threshold if none binds appreciably more strongly?
We obtain the sharp leading cost per mode uniformly in their
number. For fractional powers of the Laplacian the cost is
set by the sharp Sobolev inequality. A trace estimate separates
the modes into disjoint regions and gives a quantitative
description of nearly minimizing potentials. For these potentials
we predict the entire eigenvalue count as the attraction increases,
with an allowance at each jump. The high-coupling limit is uniform
even when the rank diverges. For the ordinary Laplacian we also
compute the price under an inverse-square
cap. These prices control extra eigenvalues of shrinking wells
with a common spectral floor in dimensions four and above.
Radial examples attain them while prescribing individual levels
below the oscillator ground state.

\end{abstract}

\section{What does one more level cost?}

A well just strong enough to bind one state costs a definite
amount. Why must a second state pay again? The two states
can occupy the same region. Even their squares need not
look different.

We first compute the price for round wells. To see why
irregular wells pay it too, divide space into shells of equal
cost. One linear condition per cut produces a wave whose
average vanishes on every separating sphere. The key is to
show that such a wave has little energy near \emph{all} cuts
together. This uses a pointwise bound on the well.

Without that bound we let the operator choose the pieces.
Large powers suppress the weaker modes. When doubling the power
barely changes the trace, similar columns identify disjoint
regions, each supporting a nearly critical test. When the trace
falls substantially, the drop itself improves the estimate.
Both arguments use the hypothesis that no direction binds much
more strongly.

What can we predict if the well costs almost exactly this price?
For the ordinary Laplacian in dimension four, multiply the normalized
attraction by two. There is still about one bound state per well.
Multiply it by four and there are about six. The transition comes
at three, where five spherical harmonics enter together. Theorem
\ref{thm:deepen} predicts the entire sequence of transitions.
One test on the sum of the local profiles pays for all interactions,
even if small wells sit inside much larger ones.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2cm,y=.31cm]
\draw[->] (1.3,0)--(4.85,0) node[right]{factor};
\foreach \x in {2,3,4} {\draw (\x,.14)--(\x,-.14) node[below]{\x};}
\draw[thick] (1.48,1)--(2.96,1) (3.04,6)--(4.5,6);
\draw[dashed] (3,0)--(3,6.6);
\draw[fill=white] (3,1) circle (2pt) (3,6) circle (2pt);
\node[left] at (1.48,1) {one};
\node[left] at (2.92,6) {six};
\end{tikzpicture}
\caption{Limiting count per near-optimal well in dimension four
near the first excited threshold. The extra five modes arrive
together. Open circles leave the count at the threshold unspecified.
The theorem allows a neighborhood of each jump.}
\end{figure}

\subsection{A strong inward force can hide small gaps}

Can pulling harder towards the center bring two energies closer
together? An inward force bound controls the first angular excitation.
A radial excitation presents a different problem. Removing the radial
volume element introduces the term
\[
                 \frac{(n-1)(n-3)}{4r^2}.
\]
Its derivative changes sign at the very dimension where the
gap estimate breaks down.

The modulus of convexity in Andrews and Clutterbuck~\cite[Theorem~1.3]{ac}
controls changes of slope between points. We allow the radial slope
to decrease sharply. The comparison with critical spectral optimization
is also useful. Frank, Gontier and Lewin~\cite[Theorem~7 and Section~9]{fgl} study
concentration of optimizing sequences for the critical spectral
inequality. Our upper form bound constrains the entire top of
the spectrum. Li and Zeng~\cite[Theorem~1.1]{lz} give a fractional
decomposition for optimizing sequences of fixed rank when $0<s<1$.
Here the starting potential need not optimize the unrestricted
eigenvalue problem.
The rank can grow arbitrarily fast as the allowed spectral
window shrinks. Lee, Oveis Gharan and Trevisan~\cite[Theorem~1.5]{lot}
also use disjoint regions in a spectral embedding. Our estimate
charges their cost to a trace difference independent of rank.

There is a closer precedent for the cost. Glaser, Martin, Grosse
and Thirring~\cite[eq.~(34) and Section~3]{ggmt} already obtain
the radial bound without a cap and separate scales to attain
its constant in a fixed angular momentum sector. In their radial
equation the parameter is $h=\ell+1/2$. In logarithmic radius
their integral $\int r^{2p-1}W^p\,dr$ becomes $\int w^p\,ds$.
Here the individual oscillator energies are prescribed, the
support shrinks and a cap can force the optimal profile to change.
We count traversals of a single interval, including reversals.

For a single mode we use Frank's counting bound~\cite[Example~3.3]{frank}
and the stability theorem of Chen, Frank and Weth~\cite[Theorem~1]{cfw}.
Their Sobolev parameter is $2s$ in our notation. The difficulty
is to obtain the same leading cost for every mode at once.

\begin{statementblock}{Theorem}{force}{The dimension threshold}

Let \(V\) be smooth and radial on \(\mathbb R^n\) with \(V'(r)\ge 2r\). The fundamental gap of \(-\Delta+V\) is at least two in dimensions one through three, with equality only for \(V=r^2+\mathrm{constant}\). From dimension four on, one can prescribe any finite list of distinct levels below \(n\) in a single such well by subtracting a nonnegative decreasing radial defect \(W\) from the oscillator inside an arbitrarily small ball. At a fixed cap \(B>(n-2)^2/4\) on \(r^2W\), the sharp limiting cost in \(\int W^{n/2}\) is the number of inserted levels times the single passage price in (3). The force condition allows negative radial curvature.

\end{statementblock}

\section{Lower dimensions}\label{sec:1}

Let \(u\) be the positive radial ground state at energy \(E\). In the first angular channel (the odd channel in one dimension) the operator \(H_1\) satisfies

\[ (H_1-E)(ru)=-2u',\quad (H_1-E)(-u')=V'u.\]

Here \(u'<0\) by integrating \((r^{n-1}u')'=r^{n-1}(V-E)u\) on the two sides of the unique turning point. Thus \(ru-u'\) is a positive supersolution at \(E+2\). Testing on compact annuli by the ground state transform and closing gives the bound in every nonconstant angular channel, in every dimension. Equality requires \(V'=2r\) everywhere by the nonnegative residual tested locally on an approximating sequence for a positive lowest mode. This settles the line by parity and oscillation.

For \(n=2,3\) put \(\psi=r^{(n-1)/2}u\) and write the first excited radial half-line mode as \(\eta\psi\) at \(E+g\). Orient it positive at infinity. It has one node and \(\eta\) is strictly increasing by integrating \(-(\psi^2\eta')'=g\psi^2\eta\) from the origin. In particular \(\eta(0)<0\). For the conjugated potential \(Q=V+(n-1)(n-3)/(4r^2)\),

\[ \frac{g^2}{2}\int r\eta\psi^2
 =\frac g2\int\eta'\psi^2
 =\int Q'(\eta-\eta(0))\psi^2 >2\int r\eta\psi^2.\]

The moment is positive by orthogonality and strict ordering. The first equality tests the ratio equation by \(r\). For the second, pair \((-\partial_r^2+Q-E)(-\psi')=Q'\psi\) with \((\eta-\eta(0))\psi\) and integrate by parts. The subtraction is essential. The regular radial expansion \(\eta-\eta(0)=O(r^2)\) makes the boundary Wronskian \(O(r^{n-1})\) and the integral finite. At infinity use smooth cutoffs. After transferring derivatives the cutoff errors involve only products of the waves and first derivatives, integrable there. The left integrand with \(Q'\) is nonnegative, so monotone exhaustion suffices even for fast growth. The strict inequality uses \(Q'\ge2r\). Thus the bound is sharp only for the oscillator plus a constant.

\section{Arbitrary insertion from dimension four}\label{sec:2}

\begin{statementblock}{Proposition}{radial}{Insertion below the ground level}

Fix \(e_1<\cdots<e_m<n\). There exist nonnegative nonincreasing smooth radial \(W\) supported in balls shrinking to zero such that \(V=r^2-W\) has precisely these first \(m\) eigenvalues, each simple. For each fixed \(j\ge1\) eigenvalue \(m+j\) tends to oscillator eigenvalue \(j\), counting multiplicity and indexing from one. The waves of the prescribed levels concentrate at the origin.

\end{statementblock}

\begin{namedproof}{Proposition}{radial}{Proof}

First take any fixed oscillator with a bounded smooth compact perturbation as background \(H\). Choose a nonzero smooth nonnegative nonincreasing radial bump \(b\) supported in the unit ball. Subtract \(t b_s\), where \(b_s=s^{-2}b(x/s)\). Tune \(t>0\) to put the new ground at any \(e<\lambda_1(H)\), using continuity, strict decrease by positivity, and a compact trial. Then

\[ t\longrightarrow t_*=\inf_{f\ne0}
             \frac{\int|\nabla f|^2}{\int b|f|^2}
             \quad(f\in\dot H^1)\]

as \(s\downarrow0\). Indeed any fixed supercritical strength sends the bottom to minus infinity by scaling a compact trial. Below threshold there is uniform form coercivity up to addition of a constant. The ground waves are then precompact in \(L^2\). Their limit solves \(Hf=ef\) away from zero, hence everywhere. To see this, \((H-e)f\) locally belongs to \(H^{-2}\) and is supported at a point. No nonzero sum of delta derivatives belongs to that space for \(n\ge4\), by the Fourier integral, including logarithmic divergence at four. This is impossible. The same removability argument for the tuned waves shows that they tend weakly to zero. Their mass outside each fixed ball tends to zero by local compactness and tightness there, testing the equation with a squared exterior cutoff times the wave.

All other eigenvalues converge in order to the old ones. The upper bound follows by adjoining the tuned ground to a fixed finite background trial space, using weak convergence, its eigen-equation and the negative sign of the perturbation. For the lower bound, on a codimension-one space

\[           t\int b_s |f|^2\le\theta\int|\nabla f|^2,\quad\theta<1\]

uniformly for small \(s\). Indeed the weighted embedding from \(\dot H^1\) is compact by local Rellich, and the top eigenvalue of \(b^{1/2}(-\Delta)^{-1}b^{1/2}\) on \(\{b>0\}\) is simple by strict kernel positivity. Scale its complementary inequality. Intersect the new first \(j+1\) modes with this space. An orthonormal \(j\)-frame there has bounded background form and converges subsequentially strongly in \(L^2\). For every fixed combination, the limiting background energy is at most the liminf of perturbed energies. Indeed the energy in a small ball is nonnegative up to bounded potential and localization errors by \(t/t_*\to1\) and bounded gradients. More explicitly split by a smooth quadratic partition at radius \(\delta\) with derivatives \(O(1/\delta)\). The inner gradient minus bump is at least \(-o_s(1)\) for fixed \(\delta\). The localization loss after passage to the limit is bounded by \(C\int_{\delta<r<2\delta}|f|^2/r^2\), which vanishes by Hardy. Use lower semicontinuity outside and send \(\delta\) to zero. Min-max proves the assertion.

These arguments are uniform on compact boxes of targets strictly below the old bottom and compact families of background perturbations in sup norm, by subsequences. Insert the largest target first, then successively smaller ones. At each step choose one smaller scale uniformly on a closed box of disjoint target intervals around the desired list. Previous tuned coefficients are continuous in their targets by strict monotonicity and continuity, so these backgrounds are compact. Make the sum of all shifts of earlier levels smaller than the least box half-width, and control any desired finite number of subsequent levels as well. For the resulting continuous map \(F\) to the first \(m\) ordered eigenvalues, the map \(x\mapsto e+x-F(x)\) sends the box to itself. Brouwer gives exact targets. Shrink the outer radius, increase the number controlled and decrease the errors along a diagonal sequence. Removability and the exterior estimate prove concentration for all prescribed waves.\end{namedproof}

\section{Two sharp costs}\label{sec:3}

Write \(S_n\) for the best constant in \(\int|\nabla f|^2\ge S_n\|f\|_{2n/(n-2)}^2\) and \(H_n=(n-2)^2/4\). Under the preceding shrinking support and exact spectral constraints the separate infima of the limiting inferior costs are

\[            \|W\|_{n/2}:\ m^{2/n}S_n,\qquad
            \sup r^2 W:\ H_n .\]

Indeed the first \(m\) levels are radial, since every nonradial eigenvalue has multiplicity at least two for radial potentials in these dimensions. Cut the \(m\)th wave at its \(m-1\) radial nodes, normalizing each piece separately. All nodes tend to zero. Otherwise the last exterior piece would have Rayleigh quotient at least \(n\) by zero extension beyond the support. Each piece therefore concentrates, the last by the exterior argument above. For a fixed small \(\delta\), localize each inside \(2\delta\) with cutoff one inside \(\delta\). Its kinetic energy tends to infinity by concentration and Rellich. Its kinetic energy minus attraction is bounded above by testing its Dirichlet equation with the squared cutoff times the piece. Sobolev and Hölder force at least \(S_n-o(1)\) in \(L^{n/2}\) on each disjoint nodal domain, and Hardy gives the other bound.

For the first upper bound use bumps approximating \((1+r^2)^{-2}\) by smooth monotone truncations and rescaling. Testing against the sharp Sobolev optimizer \((1+r^2)^{-(n-2)/2}\) gives \(t_*\|b\|_{n/2}\to S_n\). For the second use smooth monotone bumps bounded by \(r^{-2}\) agreeing with it up to arbitrarily small relative error over arbitrarily long logarithmic intervals. Test with \(r^{-(n-2)/2}\) cut off on those intervals to obtain \(t_*\sup r^2b\to H_n\). For each fixed bump the scales above can be separated arbitrarily. The powers of the \(L^{n/2}\) norms then add up to vanishing error by truncation to disjoint annuli, while the weighted sup tends to the maximum since \(r^2b\) vanishes at both ends. Take a diagonal sequence. The two optima need not use the same shapes.

\section{The exact tradeoff}\label{sec:4}

Fix \(h=(n-2)/2\), \(H=h^2\), \(p=n/2=h+1\) and a cap \(B>H\) on \(\sup r^2W\). The infimum of \(\liminf\int W^p\) in the same insertion problem equals

\[ m|\mathbb S^{n-1}|\int_{-h}^h
       \frac{v(z)^p}{v(z)-H+z^2}\,dz,\qquad
 v(z)=\min\{B,\ p(H-z^2)/(p-1)\}.                                  \tag{3}\]

Use zero endpoint limits. The cost is constant above \(B=pH/(p-1)\), and diverges like \(m|\mathbb S^{n-1}|\pi H^p/\sqrt{B-H}\) as \(B\downarrow H\). Even a sequence with limiting upper cap \(H\) has unbounded cost.

\textbf{Lower bound.} Put \(s=\log r\), \(w=r^2W\), and use the radial eigenfunction \(f\) for the last target \(e_m\). The logarithmic derivative \(z=(r^h f)_s/(r^h f)\) satisfies

\[             z'=H-z^2-w+r^4-e_m r^2,\qquad
             \int W^p=|\mathbb S^{n-1}|\int w^p ds .\]

Before leaving a support ball of radius \(\delta\to0\) it must traverse the interval from \(h-o(1)\) to \(-h+o(1)\) at least \(m\) times. It starts at \(h\) by regularity and each of the \(m-1\) nodes resets \(-\infty\) to \(+\infty\). Outside the ball the decaying oscillator solution has no zero since \(e_m<n\). Its logarithmic derivative at the boundary tends to \(-h\) since the singular \(r^{2-n}\) coefficient cannot vanish below the oscillator bottom. This follows by reduction of order from the regular solution, integrating \(r^{1-n}/f_{\rm reg}^2\).

\subsection{What near equality forces}\label{what-near-equality-forces}

We prove a stronger lower bound. It charges the defect even for deviations during a passage. For support radius \(\delta\) put \(D=(H-z^2-|e_m|\delta^2)_+\). For \(D>0\) define

\[ v_\delta=\min\{B,pD/(p-1)\},\qquad
 j_\delta=\frac{v_\delta^p}{v_\delta-D}.\]

Set both to zero when \(D=0\). The function \(a^p/(a-D)\) on \(D<a\le B\) takes its minimum at \(v_\delta\). In fact at every regular point inside the ball

\[      w^p\ \ge\ j_\delta(-z')+|w-v_\delta|^p .                 \tag{4}\]

For \(D>0\) use \(-z'\le w-D\). At \(a=v_\delta\) the function \(a^p-j_\delta(a-D)\) vanishes. Its derivative is zero or, at the upper constraint, nonpositive. The tangent remainder of \(a^p\) at \(v_\delta\) is at least \(|a-v_\delta|^p\) for nonnegative arguments. Indeed \(p\ge2\), so the increase of \(t^{p-1}\) over any interval of length \(u\) is at least \(u^{p-1}\). Integrate this inequality on either side of the point of tangency. For \(D=0\) the assertion is equality.

Integrate the first term using a primitive of \(j_\delta(z)\) separately between poles. Each of the \(m\) traversals gives the full integral over \([-h,h]\) up to \(o(1)\), since the primitive is constant outside this interval and the last endpoint tends to \(-h\). This counts reversals with their sign. The integrands are uniformly bounded for fixed \(B>H\). Taking limits gives the lower bound in (3). It also shows that along every sequence whose costs converge to (3),

\[           \int_{-\infty}^{\log\delta}|w-v_\delta|^p\,ds\to0 .\]

This compares the force defect with the optimal control along its own logarithmic derivative. It leaves the distances between successive concentration scales free.

\textbf{Upper bound.} Use a slightly lower cap \(H<B'<B\) in \(v\). Solve \(z'=H-z^2-v(z)\) starting at zero. The solution decreases from \(h\) to \(-h\) on the full line since near the ends the right side is \(-(H-z^2)/h\). Put \(w=v(z)\) and \(b(r)=w/r^2\). On the uncapped pieces \((\log w)'=2z/h\le2\), and on the plateau it is zero. Thus \(b\) is nonincreasing. Its ends are of the form \(C/(1+c r^2)^2\) by the hyperbolic tangent solution on each tail. Integrating \(z\) gives a positive solution \(f=r^{-h}\exp(\int_0^s z)\) of \(-\Delta f=bf\) regular at zero and asymptotically proportional to \(r^{2-n}\) at infinity. It belongs to \(\dot H^1\). Testing with it and using the ground state transform give \(t_*=1\). Changing variables from \(s\) to \(z\) gives exactly the integral in (3) for one passage at \(B'\).

Truncate smoothly at large radius and mollify with a smooth radial decreasing approximate identity. This preserves radial decrease and approximates both in \(L^p\) and in weighted sup norm (first use tail decay, then uniform continuity on compact sets). The threshold converges to one by Sobolev and Hölder. Rescale to unit support and use the separated insertions above. With the slack \(B-B'\) their weighted sup obeys the actual cap. Send \(B'\) to \(B\). The divergence follows by integrating \(B^p/(B-H+z^2)\) on a fixed neighborhood of zero, the rest staying bounded.

\section{Shape of every minimizing sequence}\label{sec:5}

The freedom in the scales is the only one in the critical norm. Let \(Z\) solve \(Z'=H-Z^2-v(Z)\), \(Z(0)=0\), using the actual cap \(B\). Write \(U(s)=v(Z(s))\). Extend \(w\) by zero outside the support ball in logarithmic coordinates. For any sequence whose costs converge to (3), there are \(m\) centers \(s_1<\cdots<s_m\) with successive differences tending to infinity and

\[      \left\|w-\sum_{j=1}^m U(\,\cdot-s_j)\right\|_{L^p(\mathbb R)}
                    \longrightarrow 0 .                         \tag{5}\]

Choose any crossing of zero by \(z\) on each of its \(m\) passages. On translating that crossing to time zero the perturbed equation differs from the autonomous equation by a term tending to zero in \(L^1\) on bounded time intervals. Indeed (4) controls \(w-v_\delta\) in \(L^p\), the functions \(v_\delta\) tend uniformly to \(v\) extended by zero outside \([-h,h]\), and \(r^4-e_m r^2\) is uniformly small inside the ball.

To justify a fixed window \([-R,R]\), stop at a pole, the boundary of the ball or the first exit from \([-h-1,h+1]\) in the dependent variable. On the stopped interval the autonomous field is Lipschitz. Gronwall in each direction gives uniform convergence to \(Z\) there. Since \(|Z|<h\) on this compact window, an exit or pole is impossible, and the final boundary value \(-h+o(1)\) is excluded too. The windows therefore lie on distinct nodal intervals, so the centers separate. Equation (4) gives convergence of the translated defects to \(U\) in \(L^p\) on each window.

Finally each window captures \(\int_{-R}^R U^p+o(1)\) in logarithmic coordinates. The full integral of \(U^p\) is the one-passage price divided by the sphere area, by the same change of variables as in the upper bound. Thus after the sequence limit, the mass outside the windows vanishes as \(R\) increases. The translated profile tails also vanish in norm, proving (5).

\section{Many nearly critical modes without symmetry}\label{sec:6}

Why should each additional level pay the full price? In a round well a radial wave crosses a zero between successive pieces. For an arbitrary well we impose only one mean per cut. Positivity turns a vanishing mean into a cheap place to cut the wave itself.

\begin{statementblock}{Theorem}{threshold}{The price per nearly critical direction}

Take \(n\ge3\), \(p=n/2\), \(H=(n-2)^2/4\) and \(B>H\). Write \(P(B)\) for (3) with \(m=1\). Take any measurable \(0\le W\le B/|x|^2\) in \(L^p(\mathbb R^n)\). On the homogeneous Sobolev space with squared norm \(D(f)=\int|\nabla f|^2\) suppose

\[ \begin{aligned}
 \int W f^2&\le (1+\eta)D(f)&&\text{for every } f,\\
 \int W f^2&\ge (1-\eta)D(f)&&\text{on a real subspace of dimension }m.
 \end{aligned}\]

Then for all sufficiently small \(\eta\ge0\),

\[                   \int W^p\ge m[P(B)-C_{n,B}\eta].\]

The constants are independent of \(m\) and the support. The leading price is sharp even for arbitrarily large \(m\). The same limiting price per extra eigenvalue holds in dimensions four and above for shrinking wells of arbitrary shape with a common spectral lower bound.

\end{statementblock}

\subsection{The price of one test}\label{the-price-of-one-test}

Suppose \(\int W f^2\ge (1-\tau)D(f)>0\) for one test. Then \(\int W^p\ge P(B)-O_{n,B}(\tau)\). First truncate \(W\) in height and radius, allowing arbitrarily small extra loss in \(\tau\) by Holder and Sobolev. Replace the truncated well and \(|f|\) by their symmetric decreasing rearrangements. The numerator does not decrease by Hardy-Littlewood, and the denominator does not increase by Polya-Szego. The radial cap is preserved by ordering distribution functions.

Multiply this bounded radial well by its threshold strength \(t_*\le(1-\tau)^{-1}\) from the insertion proof. Compactness gives a positive radial optimizer solving the zero-energy equation. It is regular at zero and proportional to \(r^{2-n}\) outside the support by finite Sobolev norm. Thus its logarithmic derivative travels from \(h\) to \(-h\). We need only the first part of (4). At a descending crossing with \(|z|<h\) minimize \(w^p/(w-H+z^2)\) over \(H-z^2<w\le t_*B\). This gives the integrand of (3) with cap \(t_*B\) for every \(p>1\), including dimension three. Ascending crossings cost nothing in this lower bound. Since \(P\) is nonincreasing, we obtain

\[        \int W^p\ge (1-\tau)^p P(B/(1-\tau)).\]

The price is locally Lipschitz for \(B>H\) by (3), since where the cap binds the denominator stays bounded away from zero locally in \(B\). Removing the truncation proves the assertion.

\subsection{One mean costs one dimension}\label{one-mean-costs-one-dimension}

In the coordinates \(s=\log |x|\), \(\omega=x/|x|\) put \(u=|x|^h f\), \(w=|x|^2W\). On the cylinder \(\mathbb R\times\mathbb S^{n-1}\),

\[ D=\int (|\nabla u|^2+Hu^2),\qquad
 \int W f^2=\int w u^2,\quad \int W^p=\int w^p .\]

The identities extend by density from tests away from the origin. The form \(Q=(1+\eta)D-\int w u^2\) is nonnegative and \(0\le w\le B\).

Set \(a=\max\{P(B)/2,\int w^p/m\}\). Partition the cylinder into at most \(m\) consecutive strips, cutting each time cost \(a\) has accumulated and leaving the last strip uncut. Use only cuts strictly before the total cost. Consecutive cuts are separated by at least \(P(B)/(2B^p|\mathbb S^{n-1}|)\). Choose a vector in the given subspace with \(D=1\) whose trace has mean zero on every cut. There are at most \(m-1\) linear constraints. Thus \(Q(u)\le2\eta\).

We claim that on disjoint collars of fixed small half-width \(d\) about these cuts,

\[     \sum_{\rm collars}\|u\|_{H^1(\text{middle half})}^2
                  \le C Q(u).                                  \tag{6}\]

Choose \(d\) small enough that on each collar \(Q\) controls the \(H^1\) norm squared for zero boundary values by the interval Poincare inequality. Write \(u=u_+-u_-\) with nonnegative parts. Replace each part on each collar by the solution \(v_\pm\) of

\[     -(1+\eta)\Delta v+((1+\eta)H-w)v=0\]

with its original boundary trace. The solutions are nonnegative by testing their negative parts. The errors \(e_\pm=u_\pm-v_\pm\) vanish at the collar ends. Form orthogonality, global nonnegativity on the replaced functions and \(Q(u_+)+Q(u_-)=Q(u)\) give \(\sum_{\pm,\rm collars}\|e_\pm\|_{H^1}^2\le C Q(u)\).

On each middle three quarters the supremum of each \(v_\pm\) is at most a fixed multiple of its infimum by interior Harnack, using a finite chain on the connected cross section. The smaller of the two infima is bounded by \(C\sum_\pm\|e_\pm\|_2\), since at each point one original part vanishes. The means of \(v_+\) and \(v_-\) at the cut differ by at most \(C\sum_\pm\|e_\pm\|_{H^1}\) by the trace theorem and the imposed zero mean. Thus both suprema are bounded by this last quantity up to a constant. The interior energy estimate, obtained by testing with a squared cutoff times \(v_\pm\), controls both gradient norms on the middle half as well. Adding back the errors proves (6).

Cut \(u\) to zero near each section with a smooth multiplier \(\cos\theta\), equal to one off the middle halves, with \(|\theta'|\le C/d\). By (6) the retained part has \(D\ge1-C\eta\). The sum of the forms of the cosine and sine parts is \(Q(u)+(1+\eta)\int|\theta'|^2u^2\). Discarding the nonnegative sine part leaves form at most \(C\eta\). On some strip the nonzero retained test therefore has \(Q/D\le C'\eta\). Apply the one-test estimate to the well restricted to this strip. It gives \(a\ge P(B)-O(\eta)\), excluding \(a=P(B)/2\) for small \(\eta\). This proves the threshold bound.

\subsection{Sharpness for every rank}\label{sharpness-for-every-rank}

On the whole cylinder solve \(z'=H-z^2-v(z)\) with \(z(0)=0\). It decreases from \(h\) to \(-h\), approaching both endpoints exponentially. Set \(w=v(z)\) and \(\phi=\exp(\int_0^s z)\). Then \(\phi\in H^1\), the cost equals \(P(B)\) by substitution, and \(D-\int w u^2\) is the integral of \(|u_s-zu|^2+|\nabla_{\mathbb S}u|^2\). The angularly constant \(\phi\) realizes equality.

Truncate the well to a long strip and cut off \(\phi\) inside it to obtain quotient at least \(1-\eta\). Translate this pair to \(m\) disjoint strips. The tests give the lower form inequality. For the upper one, localize to individual strips by a partition of squared sum one. Between neighboring strips rotate from one weight to the next by a quarter circle across a gap of length \(L\). The partition costs at most \(\pi^2\|u\|_2^2/(4L^2)\le\eta D(u)\) for large \(L\), independently of \(m\). Each localized test sees just one well. This proves sharpness as \(\eta\) decreases to zero.

\subsection{From a lower floor to a cluster at threshold}\label{from-a-lower-floor-to-a-cluster-at-threshold}

Now assume \(n\ge4\).

Let \(A=-\Delta+V\) with \(V\) smooth, bounded below and confining. Subtract bounded nonnegative wells supported within \(\delta\) of finitely many fixed sites. Assume \(A_\delta\ge b\) uniformly, and impose the cap in the distance to each site on its own well. Fix \(E\) outside the spectrum of \(A\). If \(m_\delta\) is the excess number of levels strictly below \(E\), counting multiplicities, then

\[           \sum_j\int W_j^p\ge m_\delta[P(B)-o(1)] .             \tag{7}\]

No bound on \(m_\delta\) is needed. To see this, first take a small fixed radius \(R\) with disjoint site balls. Each \(W_j\) on the full space satisfies the upper form bound with \(\eta\le C R^2+C/\log^2(R/\delta)\). Indeed split a test by cosine and sine, retaining it inside \(\delta\) and cutting it off by \(R\) with angle linear in log radius on the annulus. Hardy bounds the partition error by \(C D/\log^2(R/\delta)\) and the retained squared norm by \(C R^2D\). Apply the floor to the retained part, since \(V\) is locally bounded.

Take an \(m_\delta\)-dimensional space below \(E\) orthogonal to all old modes below \(E\). Its unit vectors concentrate at the sites. Indeed \(A_\delta\) converges in strong resolvent sense to \(A\) by agreement on tests avoiding the sites. These are an operator core by the point removability argument in the insertion proof (applied to the orthogonal complement of their image under \(A-z\) for \(z\) below both spectra). Hence the lower spectral projections converge strongly, so every such sequence tends weakly to zero. On multiplying by a fixed smooth exterior cutoff \(\chi\) vanishing near the sites, the identity

\[ \langle A\chi u,\chi u\rangle
 =\operatorname{Re}\langle A_\delta u,\chi^2u\rangle+
   \int|\nabla\chi|^2|u|^2\]

gives compactness in \(L^2\) by confinement. Here \(\|A_\delta u\|\) is bounded by the fixed spectral window. This proves concentration.

Cut the vectors off inside the site balls, keeping smaller neighborhoods of all sites. The same identity with \(A_\delta\) on both sides gives a subspace of dimension \(m_\delta\) on the direct sum of Dirichlet balls with squared norms \(1+o(1)\) for images of unit vectors and form of \(-\Delta-\sum W_j\) at most \(E+C+o(1)\). Its Dirichlet norm squared is at least \(c/R^2\) by Poincare. Hence the direct sum has at least \(m_\delta\) directions with weighted quotient at least \(1-C'R^2\) for small \(\delta\). Allocate these by the eigenvalue counts of the separate compact weighted forms on the balls. Zero extension and the threshold bound apply on each. Send \(\delta\) to zero first and then \(R\) to zero to obtain (7).

The radial construction below the oscillator ground in (3) attains (7) for each \(m\) and any distinct prescribed levels there. A diagonal choice allows \(m\) to increase arbitrarily.

\section{Removing the pointwise bound}\label{sec:7}

Without a cap one can put an entire well inside a collar. Cutting at prescribed radii can then be expensive. Instead we locate disjoint pieces by comparing columns of a high power of the interaction operator.

\begin{statementblock}{Theorem}{uncapped}{Uniform cost and shape without a cap}

For \(m\ge1\) in the two form inequalities of the threshold theorem replace the Dirichlet energy by \(D_s(f)=\|(-\Delta)^{s/2}f\|_2^2\) on the homogeneous Sobolev space in \(\mathbb R^n\), where \(0<s<n/2\). Let \(p=n/(2s)\), \(q=2p/(p-1)\) and let \(S\) be the sharp constant in \(D_s(f)\ge S\|f\|_q^2\). For arbitrary \(0\le W\in L^p\) and \(0<\eta<1/2\) there are constants \(C,\gamma>0\) depending only on \(n,s\) such that

\[         M:=S^{-p}\int W^p\ \ge\ m(1-C\eta^\gamma).\]

The leading constant is sharp uniformly in the number \(m\) of directions. If also \(M\le m(1+\epsilon)\), \(0\le\epsilon\le1\), there are \(m\) translates and dilates \(b_j\) of the probability density proportional to \((1+|x|^2)^{-n}\), each of integral one, such that

\[ \frac1m\int\left|S^{-p}W^p-\sum_{j=1}^m b_j\right|
              \le C\sqrt{\epsilon+\eta^\gamma}.\]

In particular (7) holds at \(s=1\) without the cap with \(P(B)\) replaced by \(S_n^{n/2}\), even for unbounded excess.

\end{statementblock}

\subsection{From a trace to disjoint tests}\label{from-a-trace-to-disjoint-tests}

For a positive semidefinite contraction \(K\) define \(P_a(K)\) to be the supremum of \(\sum_j\|1_{E_j}K1_{E_j}\|^a\) over finite families of pairwise disjoint measurable sets. It measures how many large responses one can obtain on separate pieces. Write \(T_t=\operatorname{Tr}K^{2t}\). If \(K\) also preserves nonnegativity, then for every integer \(t\ge1\) with \(K^t\) Hilbert-Schmidt and every \(a\ge1\),

\[            T_t\le P_a(K)+C_a(T_t-T_{2t}).                     \tag{P}\]

This is useful because the error is a \textbf{drop} in the very trace we want to bound.

First take a finite matrix with nonnegative entries. Normalize its powered columns \(K^t e_i=\sqrt{w_i}u_i\), omitting zero columns. Set \(c_{ij}=\langle u_i,u_j\rangle\in[0,1]\) and

\[ d_i=1-\sum_j w_j c_{ij}^2+\sum_j w_j c_{ij}(1-c_{ij}).\]

The first difference is \(1-\|K^t u_i\|^2\ge0\). Its weighted sum is \(T_t-T_{2t}\). The second sum has weighted total at most the same amount, since \(\sum_{ij}w_iw_j c_{ij}=\langle\sqrt w,K^{2t}\sqrt w\rangle
\le\sum_i w_i=T_t\). This step uses both positivity properties.

Among remaining indices choose a center \(i\) of smallest \(d_i\) and remove all remaining indices at distance at most \(1/2\) from \(u_i\) on the unit sphere, using ordinary chord distance. Repeat to exhaustion. Write \(b\) for the removed weight at this step. Since \(c_{ij}\ge7/8\) there and \(1-c^2\le3c(1-c)\) in that range, \(b\le1+3d_i\).

The full balls \(E_i\) of radius \(1/4\) about the centers are disjoint. The vector \(v=K^t u_i\) has entries \(\sqrt{w_j}c_{ij}\). Outside \(E_i\), \(c_{ij}<31/32\), so the squared norm lost by restriction is at most \(31d_i\). Moreover \(\langle v,(I-K)v\rangle\le1-\|v\|^2\le d_i\) by spectral calculus. Thus \(z=1_{E_i}v\) has squared norm at least \(1-32d_i\) and \(\|(I-K)^{1/2}z\|\le(1+\sqrt{31})\sqrt{d_i}\). The Rayleigh quotient gives \(\|1_{E_i}K1_{E_i}\|^a\ge1-C'_a d_i\), trivially also for \(d_i\ge1/64\) on enlarging the constant.

Consequently \(b\le\|1_{E_i}K1_{E_i}\|^a+C''_a b d_i\). Indeed use \(b\le1+3d_i\) for \(b\ge1/2\). For smaller \(b\) the norm power already covers it unless \(C'_a d_i\ge1/2\). The greedy choice charges \(b d_i\) to the weighted defects of the removed indices. Summing proves (P).

For \(L^2(\mathbb R^n)\) compress to finite partitions of growing boxes with mesh tending to zero, using normalized cell indicators. The compressed matrices satisfy both positivity conditions. Coordinate sets give unions of cells, so their packing values are at most \(P_a(K)\). Each eigenvalue converges by compactness and is bounded by its original counterpart by min-max. This gives convergence of both traces by domination.

\subsection{Iterating the trace drop}\label{iterating-the-trace-drop}

Use the positive Birman-Schwinger operator

\[       K=(1+\eta)^{-1}\sqrt W(-\Delta)^{-s}\sqrt W .\]

Its kernel is nonnegative by the Riesz potential formula. The map \(f\mapsto\sqrt W f\) from the energy space is compact by approximation in \(L^p\), Sobolev and local compactness. Its product with its adjoint is \((1+\eta)K\). The form bounds therefore make \(K\) a contraction with at least \(m\) eigenvalues at least \((1-\eta)/(1+\eta)\). On every piece \(E\), Sobolev gives \(\|1_E K1_E\|^p\le S^{-p}\int_E W^p\), so \(P_p(K)\le M\).

The \href{https://arxiv.org/pdf/1206.3325\#page=11}{CLR inequality of Frank, Example 3.3} applied to \(W/((1+\eta)u)\) gives \(\#\{\lambda(K)>u\}\le C_{n,s}M u^{-p}\). Integrating against \(2t_0 u^{2t_0-1}\) on \((0,1)\) gives \(T_{t_0}\le C_{n,s}M\) for a fixed integer \(t_0>p/2\). No sharp counting constant is required.

Take \(a=p+1\) and \(C_a>1\) in (P). Rearranging gives

\[ T_{2t}-P_a(K)\le(1-1/C_a)(T_t-P_a(K)).\]

We may assume \(M\le2m\). Double \(t_0\) until \(t\) first reaches \(\eta^{-1/2}\). The iterated upper bound and the \(m\) near-unit eigenvalues give, for some \(\gamma>0\),

\[       m(1-C\sqrt\eta)\le T_t\le P_{p+1}(K)+Cm\eta^\gamma.\]

Decrease \(\gamma\) to at most \(1/2\). Since \(P_{p+1}\le P_p\le M\), this proves the cost. For (7) apply this estimate on each localized space as above. Its error per direction is uniform.

\subsection{Recovering the shapes}\label{recovering-the-shapes}

The extra power in \(P_{p+1}\) pays for stability. Put \(\xi=\epsilon+\eta^\gamma\) and choose disjoint pieces with \(\sum_j\rho_j^{p+1}\ge m(1-C\eta^\gamma)\), where \(\rho_j\) is the compressed norm. Write \(M_j=S^{-p}\int_{E_j}W^p\). Then

\[ M-\sum M_j+\sum(M_j-\rho_j^p)+\sum\rho_j^p(1-\rho_j)
                  \le Cm\xi.\]

All terms are nonnegative. Discard \(\rho_j<1/2\), then pieces with \(M_j>2\). Their total cost is \(O(m\xi)\) by the last two sums. On retained pieces \(\sum(|M_j-1|+1-\rho_j)\le Cm\xi\), so their count differs from \(m\) by at most \(Cm\xi\).

On each retained piece take a real maximizer \(f\) of the restricted potential quotient with \(\|f\|_q=1\). Put \(h=W1_{E_j}/(S M_j^{1/p})\) and \(e=|M_j-1|+1-\rho_j\). Then

\[ 1\le D_s(f)/S\le M_j^{1/p}/((1+\eta)\rho_j)\le1+Ce,
 \quad \int h |f|^2\ge1-Ce .\]

Young\textquotesingle s inequality with remainder gives \(\|h^p-|f|^q\|_1\le C\sqrt e\). Indeed for \(a,b\ge0\), \(a/p+(1-1/p)b-a^{1/p}b^{1-1/p}\) dominates a positive constant times \((\sqrt a-\sqrt b)^2\) by homogeneity and Taylor expansion at equality. Integrate with \(a=h^p\), \(b=|f|^q\) and use Cauchy-Schwarz. By \href{https://arxiv.org/pdf/1205.5666\#page=2}{Chen, Frank and Weth, Theorem 1} and Sobolev, \(f\) is within \(C\sqrt e\) in \(L^q\) of a normalized optimizer. Its absolute \(q\)th power is one of the stated densities, within \(C\sqrt e\) of \(|f|^q\) in \(L^1\). Summing by Cauchy-Schwarz, restoring the discarded mass and adding or removing at most \(Cm\xi\) unit densities gives the asserted bound. For \(\xi\ge1\) the triangle inequality suffices.

For sharpness take a compactly supported Sobolev near-optimizer and its Holder dual potential, scaled to operator norm one before division by \(1+\eta\). Its cost approaches one in the normalization of \(M\). Use \(m\) disjoint translates. The off-diagonal blocks tend to zero in operator norm by decay of the Riesz kernel. Choose distances depending on \(m,\eta\) so their sum of norms is below \(\eta\). Min-max gives both form bounds.

\subsection{What happens when the well is deepened?}\label{what-happens-when-the-well-is-deepened}

A single Sobolev well has one top mode and then \(n+1\) equal modes. Can we see the same pattern for many wells at different scales? Estimates on individual pairs could accumulate. We use one test that sees their sum.

\begin{statementblock}{Theorem}{deepen}{Counting after the attraction increases}

Under the uncapped theorem\textquotesingle s hypotheses with \(M\le m(1+\epsilon)\) put \(\xi=\epsilon+\eta^\gamma\) and \(U=W/(1+\eta)\). Let \(N_U(t)\) count the strictly negative eigenvalues of \((-\Delta)^s-tU\). Set

\[ \tau_k=\prod_{\ell=0}^{k-1}
         \frac{n/2+s+\ell}{n/2-s+\ell},
 \quad F(t)=\sum_{k\ge0:\,\tau_k<t}\dim\mathcal H_k(\mathbb S^n),\]

where \(\mathcal H_k\) denotes the spherical harmonics of degree \(k\) and \(\tau_0=1\). For some \(C,\theta>0\) depending only on \(n,s\), simultaneously for \(t>0\) and \(0<h<1\),

\[ m F(t/(1+h))-Cm\xi^\theta(t/h)^p
 \le N_U(t)\le
 m F(t/(1-h))+Cm\xi^\theta(t/h)^p.                         \tag{S}\]

Thus for fixed strength between the first two thresholds the count per well tends to one. Between the second and third it tends to \(n+2\). At a jump a tiny change of amplitude can move every copy across it.

\end{statementblock}

\textbf{Proof.} Compare \(K=\sqrt U(-\Delta)^{-s}\sqrt U\) with \(m\) independent copies of the same operator for \(U_*=S b^{1/p}\), where \(b\) is a unit bubble. Its eigenvalues are \(\tau_k^{-1}\) with the indicated multiplicities. Indeed stereographic projection takes \(b\,dx\) to uniform probability on the sphere and the potential form to a constant times the squared spherical \(L^2\) norm. The energy eigenvalues are proportional to \(\Gamma(k+n/2+s)/\Gamma(k+n/2-s)\) by \href{https://arxiv.org/pdf/1205.5666\#page=6}{Chen, Frank and Weth, (18) and Proposition 1}. The constant mode gives quotient one by Sobolev equality.

Write \(D_r(A)=\sup_j j^{1/r}s_j(A)\) for decreasing singular values. On a common space, adding zero summands as needed, we will bound \(D_p^p\) of the difference by \(Cm\xi^\theta\). By Birman-Schwinger \(N_U(t)\) counts eigenvalues of \(K\) strictly above \(1/t\). Min-max at cutoffs \((1\pm h)/t\) with error threshold \(h/t\) then gives (S).

\textbf{Discarding mass.} Write \(d\mu=u\,dx=S^{-p}U^p dx\). On a disjoint union of copies of space define \(X_u=\sqrt S\,u^{1/(2p)}(-\Delta)^{-s/2}\) on each copy. CLR summed over copies gives \(D_{2p}(X_u)^{2p}\le C\int u\). For densities of total mass at most \(2m\) this implies

\[ D_p(X_u X_u^*-X_v X_v^*)^p
          \le C m^{1/2}\left(\int |u-v|\right)^{1/2}.          \tag{D}\]

Indeed \(|u^{1/(2p)}-v^{1/(2p)}|^{2p}\le |u-v|\). Expand the product difference and use \(s_{2j-1}(AB)\le s_j(A)s_j(B)\) and the corresponding sum inequality.

\textbf{A test for all interactions.} Keep at most \(m\) of the good pieces in the shape proof, discarding only the excess. Put \(u_i=u1_{E_i}\) and let \(b_i\) be their approximating densities with centers \(a_i\) and scales \(r_i\). That proof gives

\[ \sum_i\|u_i-b_i\|_1+\mu((\cup_i E_i)^c)
                   +m-\#\{i\}\le Cm\sqrt\xi .\]

Rescaling by \(1+\eta\) costs \(O(m\eta)\). Assume \(\xi\) small by CLR. For \(v_i=\sqrt{u_i}\), the diagonal energy \(\langle v_i,Kv_i\rangle\) differs from one by at most \(C\|u_i-b_i\|_1^\alpha\), with \(\alpha=(p+1)/(2p)\). Indeed this is the inverse fractional Laplacian form on \(\sqrt S\,u_i^\alpha\), equal to one for \(b_i\). Dual Sobolev bounds the form on \(L^{1/\alpha}\) and \(\|u_i^\alpha-b_i^\alpha\|_{1/\alpha}\le\|u_i-b_i\|_1^\alpha\). Apply the contraction bound to \(\sum v_i\) and subtract the diagonal energies. With \(\delta=\xi^{\alpha/2}\) we have

\[   0\le\sum_{i\ne j}\langle v_i,Kv_j\rangle\le Cm\delta.       \tag{I}\]

\textbf{Removing close pairs.} On \(L^2(\mu)\) the kernel of \(K\) after conjugation by \(\sqrt u\) is

\[ L(x,y)=c_{n,s}[u(x)u(y)]^{-(n-2s)/(2n)}|x-y|^{-(n-2s)} .\]

Thus (I) bounds its integral over different pieces. For large \(R\) keep only points of \(E_i\) with \(|x-a_i|\le Rr_i\) and \(b_i/2\le u\le 2b_i\). Discard pieces of remaining mass below \(1/2\). Total discarded mass is \(O(m(\sqrt\xi+R^{-n}))\) by the bubble tail and the summed errors. Call the remaining sets \(A_i\).

For \(r_i\ge r_j\), \(i\ne j\), delete from \(A_i\) all points within \(\sqrt{r_i r_j}\) of \(A_j\), using the original sets throughout. A deleted \(x\) is within \((1+2R)\sqrt{r_i r_j}\) of \textbf{every} point of that \(A_j\). Since \(u\le C r_i^{-n}\) on \(A_i\) and similarly on \(A_j\), we have \(\int_{A_j} L(x,y)\,d\mu(y)\ge c R^{-(n-2s)}\). By (I) these deletions cost at most \(Cm R^{n-2s}\delta\), even for many tiny pieces inside one large piece. Denote the surviving sets by \(B_i\).

\textbf{The off-diagonal operator.} On distinct surviving pieces \(L\le C R^{2(n-2s)}\) by separation and the lower bounds on \(u\). Consequently the off-diagonal part \(H\) has squared Hilbert-Schmidt norm at most \(Cm R^{2(n-2s)}\delta\) by (I). When \(p<2\) we must also control its small singular values.

Orient each pair towards the smaller scale, breaking ties by index. Partition the smaller piece \(B_j\) using at most \(C R^n\) cubes of diameter at most \(r_j/16\). In each occupied cube take \(y_0\) in \(B_j\). For \(x\) in any corresponding larger piece, \(|x-y_0|\ge r_j\). Expand

\[ |x-y|^{-(n-2s)}=|x-y_0|^{-(n-2s)}
 \left(1+\frac{|y-y_0|^2-2(x-y_0)\cdot(y-y_0)}
 {|x-y_0|^2}\right)^{-(n-2s)/2}.\]

The fraction has modulus below \(1/4\). Truncation at order \(d\) has relative error at most \(C2^{-d}\). The same monomials in \(y-y_0\) serve all larger pieces, with the density factor kept exact. Including the transpose gives rank at most \(J_d=C m R^n(d+1)^n\) and squared Hilbert-Schmidt error at most \(C4^{-d}m R^{2(n-2s)}\delta\). Hence

\[                      D_p(H)^p\le C m R^C\delta^{c}\]

for some \(c>0\). For \(p\ge2\) use \(\|H\|\le2\) and the squared Hilbert-Schmidt bound. For \(p<2\) and \(j\le 2J_0\) use \(s_j\le\|H\|_{\rm HS}/\sqrt j\). For \(2J_d<j\le2J_{d+1}\) use the order \(d\) error divided by \(\sqrt{j/2}\). Exponential decay absorbs all polynomial factors in \(d\).

Use (D) first to restrict \(K\) to the surviving sets. Subtract \(H\) and put each block on its own copy of space. Now use (D) to restore the full bubbles, starting with zero blocks for missing pieces. The total density error in each use is at most \(Cm(\sqrt\xi+R^{-n}+R^{n-2s}\delta)\). Taking \(R=\xi^{-\kappa}\) with sufficiently small fixed \(\kappa>0\) proves the asserted positive power bound.

For example, along \textbf{any} simultaneous limit \(\xi\to0\), \(t\to\infty\) we obtain

\[ \frac{N_U(t)}{mt^p}\longrightarrow
  \frac{2}{n!}\left(\frac{\Gamma(n/2+s)}{\Gamma(n/2-s)}\right)^p .\]

Indeed sum the harmonic multiplicities through degree \(k\) to get \(2k^n/n!+O((1+k)^{n-1})\), use the gamma ratio in \(\tau_k\) and then send \(h\) to zero. No relation between \(m,t\) and the accuracy of the original binding window is required.

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed
the arguments, compared them with prior work and wrote the paper.
Separate AI readers examined the dimension threshold, radial
cost and nonsymmetric estimate with a cap. The radial profile
convergence proof includes work by an earlier reader.
A further AI reader checked the trace estimate, stability
and counting comparison at arbitrary coupling.
The manuscript has not undergone external peer review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}